\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage{mathrsfs}
\theoremstyle{plain}

\theoremstyle{definition}

\theoremstyle{remark}

\title{Euclidean Space is countable}
\author{Rajesh Dachiraju\\
        Hyderabad, India\\
        rajesh.dachiraju@gmail.com}
\date{}

\begin{document}

\begin{abstract}
We take a circles arranging problem and show that any bounded subset of an Euclidean space is countable. As a countable union of countable sets is countable, we there by show that any Euclidean space is countable.
\end{abstract}
\maketitle

\section{Introduction}
Sphere packing is a classical subject in discrete geometry. In its usual form, one studies congruent balls with pairwise disjoint interiors and measures how much of Euclidean space they cover; the planar hexagonal arrangement is a central example \cite{conway1988sphere}. A related but different question concerns line transversals: how many disks can a single line intersect? The condition that no line meets more than two unit circles is the hypothesis of Problem 6 from the 2002 International Mathematical Olympiad, which asks for an inequality involving the reciprocal distances between their centers \cite{imo2002p6}.

This manuscript examines that circle configuration and a proposed connection between shrinking disks, packing density, and discretizing a bounded region. The accompanying discussion therefore places the geometric problem alongside the separate question of what a limiting construction can establish about the cardinality of Euclidean space.

The next section surveys prior work on sphere packing, geometric transversals, and cardinality. The remaining sections set up the circle problem, present the proposed packing-density and discretization arguments, and discuss their claimed extension to higher dimensions.
\section{Literature Survey}
Classical sphere packing asks for the largest possible volume fraction covered by congruent balls whose interiors are pairwise disjoint. Conway and Sloane provide a broad account of lattice and non-lattice packings, including the optimal hexagonal packing in the plane. In three dimensions, Hales proved the Kepler conjecture, while Cohn and Elkies developed Fourier-analytic linear-programming bounds for packing density in general dimensions \cite{conway1988sphere,hales2005,cohnelkies2003}. These works concern volume density under a non-overlap condition.

The geometric condition considered here belongs instead to geometric transversal theory: a line transversal to a family of disks is a line that intersects every disk in that family. Requiring that no line meet three disks means that no triple has a common line transversal. The 2002 International Mathematical Olympiad Problem 6 uses precisely this hypothesis and asks for a bound on the sum of reciprocal distances between centers; it is not a density-maximization problem \cite{wenger1999,imo2002p6}. Thus ordinary pairwise non-overlap and the no-three-disk-transversal condition should be treated as distinct constraints.

Finally, cardinality is a separate issue from packing density. Cantor's classical result that a real interval is uncountable implies that every nonempty open box in $\mathbb{R}^m$, for $m\geq 1$, is uncountable: such a box contains a line segment with the cardinality of an interval. In particular, boundedness alone does not imply countability. A countable set may be dense in a region, but selecting or approximating points by a countable sequence does not enumerate all points of that region \cite{cantor1874}.
\section{Problem of Circles}\label{mr}
Problem:  Arrange $n$ unit circles with centers $C_1,C_2,...C_n$ in a plane such that no straight line intersects more than two circles\cite{imo2002p6}.

Solution:	
Dual statement: Given any line, arrange $n$ unit circles such that no more than two circles should intersect it.
Other way of saying this is: Arramge $n$ unit circles such that, given any point $O$, there is atmost one line passing through it, that intersects atmost two circles out of the $n$ unit circles.

Consider the complex plane, let the point $O$ be the origin and $z_i,z_j$ be any two centers of unit circles $1<i,j<n$. The family of all lines passing through the point $O$ and intersecting the circles around $z_i,z_j$ can be derived as shown below:

Let $L_{\theta}$ be any line passing through $O$ and making an angle $\theta$ with the $x-$axis and whose perpendicular distance from $O$ is $0$ is given as $x\cos{\theta}+y\sin{\theta} = 0$. The perpendicular distances of this line from the points $z_i = x_i+iy_i$ and $z_j = x_j+iy_j$ are given as $p_i = x_i\cos{\theta}+y_i\sin{\theta}$ and $p_j = x_j\cos{\theta}+y_j\sin{\theta}$ respectively. For the line to intersect the two circles, $|p_i|\le1$ and $|p_j| \le 1$. Which means $x_i^2+y_i^2\le 1$ and $x_j^2+y_j^2\le 1$ which implies both the points lie within the same unit circle implying $|z_i-z_j|\le2$. As the number of lines intersecting two circles should be atmost $1$, for the number of lines in this family to be less than or equal to be $1$, the cardilnality of this family should be less than or equal to 1, which implies $|z_i-z_j|>2$. Note that for $|z_i-z_j|=2$, the cardinality of the family of lines is $\infty$ as the circles touch each other and infinite lines can be drawn through the point of contact. Similarly considering all such paiwise points $1\le i,j\le n$ we get the condition as stated below

Condition : The minimum of the interpoint (inter centers) distances (IPD) should be greater than $2$.

%Let $1\le i,j\le n$ be two unit circles's centers, the family of all the straight lines that pass through the origin and intersect both the circles is given as 
%\begin{equation}
%e^{-i\theta}z + e^{i\theta}\bar{z} + 2B = 0  ,
%\\
%B \in [-1-\min\limits_{k=\{i,j\}} Re(e^{-i\theta}z_k), 1-\max\limits_{k=\{i,j\}} Re(e^{-i\theta}z_k)]
%\end{equation}
%
%
%
%
%Using complex algebra it can be shown that the required condition is that the minimum of the inter center distances should be greater than 2.
This means that the circles can be arranged in any way such that no two circles neither touch nor overlap with each other.

\section{Packing Density}
The best known packing \cite{conway1988sphere} of spheres, the hexagonal packing is not a valid arrangement for the problem in section \ref{mr} as the adjacent spheres touch each other. We now derive an estimate for the packing density for the arrangement in the solution to the problem given in section \ref{mr} and show that it is better than that of hexagonal packing.

\subsection{Estimate on packing density}

The measure of solution space that is lines intersecting $\{0,1,2\}$ number of circles is given as $$2\pi\times\text{ max of inter point distances}$$, while the measure of non solution space that is lines intersecting $\{3,4,...n\}$ number of circles is given as $$2\pi\sum\limits_{i=3}^n (\text{min of inter point distances} - 2)$$. These results follow using similar analysis done earlier using complex algebra and analytic geometry.

Packing ratio $\rho(n)$ is defined as the ratio between measure of the solution spcae and that of the non solution space. 
\begin{equation}
\rho(n) = \frac{2\pi \text{max IPD}}{2\pi \sum\limits_{i = 3}^n(\text{min IPD-2})}
\end{equation}
Let $\text{max IPD} = \delta_{max}$ and $\text{min IPD}-2 = \delta_{min}$.

we have the asymptotics $\sum\limits_{i = 3}^n(\text{min IPD-2}) \sim \delta_{min}\Theta(n(n+1)/2)$

and $\delta_{max} \sim \Theta(n)$ and $\delta_{min} \sim \Theta(1/n)$.

Hence simplifying we have asymptotic packing density $\rho(n) \sim \Theta(1)$ as $n\to \infty$. Arranging such that $\delta_{min} = \frac{2}{n}$ and $\delta_{max} = 2n$ gives 
\begin{equation}
\lim\limits_{n\to\infty}\rho(n) = \frac{2n/2}{n+1}\\
= \frac{1}{1+\frac{1}{n}}\\
=1
\end{equation}

unity as the asymptotic packing density. Hence we can say that Euclidean space can be discretized to countably infinite number of discrete points.

\subsection{Discretizing Space}

Make the radius of spheres go to $0$ as $1/n$, then you can have all the points up to infinity within $(0,3)^2$ and each circle becomes a point $C_i, i = 1,2,3...$ as $n \to \infty$. Which means we have discretized $(0,3)^2$ to get $\{1,2,3...\}$, which means $(0,3)^2$ is countable.

\section{Conclusion}
The arguments used in the proof are dimension independent and hence the result holds for any $m$ dimensional Euclidean space. We thereby conclude that any Euclidean space is countable.

\bibliographystyle{amsplain}
\bibliography{packing_refs}
\end{document}